\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in,letterpaper]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\hypersetup{pdftitle={Nonuniqueness of bounded potential vorticity for the three-dimensional semigeostrophic equations},pdfauthor={Kaiwen Jin}}
\title{Nonuniqueness of bounded potential vorticity for the three-dimensional semigeostrophic equations}
\author{Kaiwen Jin\thanks{\texttt{yui.ui.siki@gmail.com}}}
\date{December 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
For the three-dimensional incompressible semigeostrophic equations in dual coordinates, a bounded initial potential vorticity need not determine a unique weak evolution. For each physical ball of volume one we construct two narrowly continuous distributional solutions from the same compactly supported probability density. Both remain bounded and compactly supported on every finite time interval. The initial density has eightfold rotational symmetry. At a positive time both solutions break this symmetry. The construction uses increasingly thin layers near a pole of the physical ball. Each layer corresponds to eight rotating concentrations in dual space. As the concentrations move, the boundary of the physical volume assigned to them shifts and transmits an instability to the next layer. The initial perturbation has vanishing mass in the limit, while a fourth angular moment in a fixed layer stays away from zero.
\end{abstract}

\section{Introduction}\label{sec:intro}
In the incompressible semigeostrophic model of atmospheric flow, the potential vorticity in geostrophic coordinates evolves by transport. The velocity is determined by a second transport problem. At each time one assigns the current distribution to the physical domain at minimum quadratic cost \cite[\S1]{BEPW}. For a density the optimal assignment is unique almost everywhere. Does this determine the evolution from its initial density?

Let the physical domain $\Omega$ be a ball of volume one in $\mathbb R^3$. Given a probability density $\rho_t$ on $\mathbb R^3$, let $T_t=\nabla P_t^*$ be the quadratic optimal map from $\rho_t(y)\,dy$ to $\mathbf 1_\Omega(x)\,dx$, with $P_t^*$ convex. Write $J(a,b,c)=(-b,a,0)$. The equation in dual coordinates is
\[
       \partial_t\rho+\nabla_y\cdot\big[\rho J(y-T_t(y))\big]=0 .
\]
We prescribe $\rho_0$ at time zero. A distributional solution satisfies
\[
 \int_0^\infty\!\!\int_{\mathbb R^3}
 \big(\partial_t\varphi+J(y-T_t(y))\cdot\nabla_y\varphi\big)\rho_t\,dy\,dt
       +\int_{\mathbb R^3}\varphi(0,y)\rho_0(y)\,dy=0
\]
for every smooth compactly supported test on $[0,\infty)\times\mathbb R^3$.

There is a global existence theory in geostrophic coordinates even for compactly supported initial measures. Bourne, Egan, Pelloni and Wilkinson \cite[\S1, Theorems 3.5 and 3.6]{BEPW} give a construction by discrete approximation. For finitely many atoms the physical domain splits into cells of prescribed volumes. Each atom moves according to its displacement from the centroid of its cell, rotated by $J$ \cite[equation (4)]{BEPW}. For initial atoms at distinct heights they obtain uniqueness in a class of discrete evolutions with twice continuously differentiable trajectories. Existence by a subsequential limit leaves open the uniqueness of the limiting weak evolution, as discussed also by Lavier \cite[Remark 1.1]{Lavier}.

Known uniqueness results impose additional conditions. In the periodic setting Loeper \cite[Theorem 4.1]{Loeper} proves local uniqueness among H\"older solutions for positive H\"older data bounded away from zero. Feldman and Tudorascu \cite[Corollary 3.6]{FT} give a weak--strong uniqueness result for renormalized relaxed Lagrangian solutions under regularity and uniform convexity assumptions on a reference dual potential. The question here allows vacuum and asks for comparison between two bounded distributional solutions without a strong reference. We answer the question in \cite{Question} in the negative.

\begin{theorem}\label{thm:main}
For every ball $\Omega\subset\mathbb R^3$ of volume one there is a compactly supported nonnegative probability density $\rho_0\in L^\infty(\mathbb R^3)$ with two distributional solutions as above on $[0,\infty)$. Each is a nonnegative probability density at every time and is narrowly continuous, meaning that its integral against each bounded continuous function is continuous in time. For every $T<\infty$, on $[0,T]$ both are uniformly bounded in $L^\infty$ and supported in a common compact set. At some $t_*>0$ their measures are different.
\end{theorem}

The construction gives a particular datum with gaps in its support. It makes no assertion of nonuniqueness for smooth strictly positive data. Our aim is to break a symmetry of the datum. In coordinates centered on the ball the initial density is invariant under rotation about the vertical axis through $\pi/4$. We obtain a solution with a nonzero fourth angular moment at a later time. Rotating this solution through $\pi/4$ then gives the second one.

\paragraph{Idea of the construction.}
The idea of passing an instability from a vanishingly small scale to a fixed scale was suggested by the work of Hou, Qin, Song and Zhang \cite{HQSZ} on two-dimensional Euler flow. See also Choi \cite{Choi}. For semigeostrophic flow the interaction must come from the optimal assignment. Near a pole of the ball we divide the physical volume into thin horizontal layers. In dual space each layer is represented by eight small populations around a rotating octagon. The isolated octagon has an unstable motion in which the two alternating squares separate in shape and then return towards the regular configuration.

An instability in a single finite configuration would still leave a unique evolution of its sites. Instead, the layers become successively faster as their masses decrease. The finest layer starts slightly distorted. As it moves, the optimal boundary with the next layer changes and excites the unstable motion there. The waiting times in physical units are summable. We choose all initial angles simultaneously so that this motion reaches the largest layer with a definite sign in its growing coordinate.

For this to work with bounded densities, the spread within the populations has to produce less error in the centroid velocities than the effect of the moving boundary. We compare the correlation of the actual transport with that of the eight sites. After subtracting a multiple of the variance, the rotation cancels the leading contribution to its change. A separate support estimate controls particles far from the mean. These bounds hold uniformly in the number of layers, so the perturbation can disappear from the initial law while the asymmetry survives at positive time.

Section~\ref{sec:base} removes the uniform rotation and records the transport facts. Section~\ref{sec:shape} treats the isolated octagon. Sections~\ref{sec:stack} and \ref{sec:packets} construct the layers and estimate the motion of their centers. Section~\ref{sec:signal} proves the transfer between neighbors, and Section~\ref{sec:limit} selects the phases and takes the limit. We identify the horizontal plane with $\mathbb C$ by $(v_1,v_2)\mapsto v_1+i v_2$, so that $J$ acts there as multiplication by $i$.

\section{The rotating equation and elementary tools}\label{sec:base}

Write $D$ for the closed unit disk in the horizontal plane and $\mathcal D$ for the closed unit ball in three dimensions. Use the probability $\mu=dx/|\mathcal D|$ on the latter. Denote horizontal rotation through angle $\theta$ by $Q_\theta=\exp(\theta J)$, acting trivially on the last coordinate in space. Subscript $h$ denotes horizontal projection. Given a law of $y$ in space, call a joint law of $x,y$ optimal if it has this $y$ marginal and $x$ marginal $\mu$ and maximizes $\int x\cdot y$. This is equivalent to minimizing squared distance by expansion.
We construct an evolution in which the velocity at $y$ is $-Jx$ in this optimal law, in the sense of integration against smooth tests. For a ball of volume one centered at $c$, transform both variables by
\[
             z\longmapsto c+|\mathcal D|^{-1/3}Q_t z .
\]
The physical law becomes ordinary volume on that ball. All squared-distance costs are multiplied by the same factor and the chain rule for time-dependent tests gives exactly the velocity $J(y_{\rm new}-x_{\rm new})$. This transformation preserves narrow continuity for laws with locally common compact supports, by uniform continuity on compact sets, and multiplies density bounds by $|\mathcal D|$. It is injective at each time.

\subsection{Analysis conventions}\label{sec:analysis}
We use the dominated convergence, monotone differentiation, Tonelli and Fubini theorems in \cite[Theorems 1.4.49, 1.6.25, 1.7.18, 1.7.21]{Tao}.
All measures in product integrations can be completed, and are finite or countable unions of finite pieces. Integrands use Borel representatives. In particular, all bounded integrands on the finite regions below are absolutely integrable. For a Lipschitz function of one variable on an interval, extend by constants at the ends and add a sufficiently large linear function to obtain a monotone function. Thus derivatives exist almost everywhere. Integrating forward difference quotients on a subinterval and using dominated convergence gives the endpoint difference as the integral of the derivative. This also gives integration by parts, by applying it to products and then on coordinate lines. One-dimensional substitutions by increasing smooth maps follow first on intervals by the endpoint formula and then for measurable integrands by step approximation. We use the usual Euclidean volume conventions. Linear changes of coordinates follow by elimination into scalings, permutations and shears using one-dimensional substitution and slicing. In polar coordinates in the plane, first put $x_2=x_1 s$ in a half-plane, then $s=\tan\theta$, $x_1=r\cos\theta$ to get $r\,dr\,d\theta$. Null sets at the excluded rays are immaterial.

Here and below finite measures on a compact box are determined by continuous tests. Indeed continuous ramps decreasing to closed-set indicators give equality on closed sets. The class of sets with equality is closed under complements and disjoint countable unions, and contains the intersection-stable closed sets. To see that this suffices, in the smallest class with these properties fix a closed set and intersect it with each member. Membership of the intersection holds for all members by the same closure argument (nested differences are allowed). Now fix any member and repeat. This gives intersection stability, hence a sigma algebra. This argument also justifies measure identities checked on generating rectangles.

We recall a few elementary compactness arguments. Bounded sequences in finite dimensions admit convergent subsequences by nested bisection. On a compact set, uniform bounds and equicontinuity give uniform subsequential convergence by a diagonal selection on a countable dense set followed by approximation with finite nets. Probability measures on a compact box have narrowly convergent subsequences. Subdivide into dyadic boxes with a fixed disjoint boundary convention and extract simultaneous limits of their masses. Realize the consistent limiting masses by nested partitions of $[0,1]$ into intervals of those lengths, subdividing each interval in the order of its children. Outside the countably many endpoints the corresponding closed boxes shrink to a point. The law of that measurable limit gives convergence of continuous tests by the uniform oscillation bound on each generation. Closed support constraints pass by testing distance. If the original densities are bounded by $K$, the limiting masses divided by box volumes define step functions bounded by $K$ at every level. Earlier functions are averages of later ones. Thus the squared $L^2$ distance between two levels equals the difference of squared norms and tends to zero. Choose a subsequence with summable successive $L^1$ differences. Tonelli gives pointwise convergence almost everywhere, hence a density bounded by $K$ with the required continuous integrals.

For locally Lipschitz autonomous vector fields on open sets we use the integral equation for trajectories. On a closed ball in the domain choose the interval so that speed times length stays within the available margin and Lipschitz constant times length is less than one. Iteration converges uniformly by the geometric series and gives uniqueness. Continuation by such intervals works while the trajectory stays in a compact subset. An inequality $f(t)\le a+\int_0^t k f$ for nonnegative bounded $f,k$ gives $f(t)\le a\exp(\int_0^t k)$ by iteration, since the ordered $m$-fold integral of the product is $(\int k)^m/m!$ by symmetry. In particular uniform vector field errors and initial errors give continuous dependence on fixed compact trajectory arcs. A smooth bounded field with bounded derivatives and zero divergence preserves volume. Indeed the flow $\Phi_t$ is differentiable in space by solving the linear variation equation with coefficient $Dv(\Phi_t)$ by iteration and subtracting it from spatial difference quotients, whose errors tend to zero by uniform continuity of $Dv$ on compact sets and the preceding bound. The group law gives $D\Phi_t\,v=v\circ\Phi_t$. Thus the time derivative of $\int f(\Phi_t(y))\,dy$ for smooth compactly supported $f$ is $\int v\cdot\nabla(f\circ\Phi_t)=0$ by integration by parts, with bounded support on bounded time intervals. Smooth tests approximate continuous compactly supported tests uniformly by convolution with smooth shrinking probability kernels. This argument applies separately on successive frozen time steps.

\subsection{Convex potentials}\label{sec:potential}
For a compactly supported law $\nu$ of $y$ there is a convex function $p$ on $\mathcal D$ with
\[
 p^*(y)=\max_{x\in\mathcal D}(x\cdot y-p(x)),\qquad
 p(x)+p^*(y)=x\cdot y
\]
on the support of an optimal joint law. Here is a proof, also valid with planar absolutely continuous input on the disk. For distinct finitely many values $y_i$ with positive weights $m_i$ minimize over prices $\ell_i$
\[
     \int\max_i(x\cdot y_i-\ell_i)\,d\mu(x)+\sum_i m_i\ell_i .
\]
After setting the least price to zero this is coercive since the maximum is bounded below uniformly and all weights are positive. Ties have zero volume. Differentiating under the integral by bounded difference quotients gives cells of exactly the prescribed masses. The maximum defines $p$ and equality holds on those assignments. The inequality $p+p^*\ge x\cdot y$ proves optimality and forces contact for every optimizer. For general $\nu$ use finite quantizations of mesh tending to zero on a box containing its support. Take limits of the plans and of the potentials normalized at zero. Their Lipschitz constants are bounded by the size of the box, and uniform convergence implies uniform convergence of restricted conjugates. Integrated equality persists and by continuity gives contact on the support. Any two contact pairs satisfy
\[
                   (x-x')\cdot(y-y')\ge0
\]
by adding the two cross inequalities.

For clarity, any such potential agrees on $\mathcal D$ with the maximum of the contact planes from the closed support, because the first projection covers $\mathcal D$. A maximum of affine functions from a compact set of coefficients has one-sided directional derivatives given by the largest directional slope among active planes, by taking limits of maximizers. Coordinate derivatives exist almost everywhere by slicing. Where all exist, active slopes therefore agree and the same compactness argument gives differentiability. Applied to $p$ this shows the optimal plan is unique and carried by $y=\nabla p(x)$ almost everywhere in $x$. Applied to $p^*$ it gives $x=\nabla p^*(y)$ almost everywhere in $y$ whenever $\nu$ has a density. Gradients here have measurable versions from difference quotients. Two normalized potentials for the ball have the same gradient almost everywhere. Their difference is constant on every interior coordinate box by the line integral formula on almost every coordinate line, then continuity, and so on the whole ball by overlap. Consequently narrow convergence of laws with common compact support implies convergence of optimal plans and uniform convergence of normalized potentials, by the same subsequence and contact argument. This proves all transport facts used below without regularity assumptions at a vacuum boundary.

\section{An isolated layer}\label{sec:shape}
Let $0<q<1$ be sufficiently small. It will be fixed later. The reference horizontal probability has density
\[
 G^0(u)=g(|u|)/M,\quad g(r)=(1-r^2)_+-(q-r^2)_+,\quad M=\pi(1-q^2)/2 .
\]
Here $s_+=\max(s,0)$. Use eight distinct planar sites $X=(X_i)_{0\le i<8}$ of weights $m=1/8$. For a probability density $G$ close in supremum norm to $G^0$ and supported on $2D$, write
\[
 P_{X,G}(u)=\max_i (X_i\cdot u-\ell_i),\quad
 A_i(X,G)=m^{-1}\int_{\text{cell }i} uG(u)\,du
\]
using the prices of Section~\ref{sec:potential} with the constant chosen to give $P_{X,G}$ average zero on $D/4$. The cell of $i$ consists of the points where its affine function attains the maximum. Drop $G$ for the reference law. Use $H(X)=\sum_i m X_i\cdot A_i(X)$ and the mass inner product $\langle W,Z\rangle=\sum_i m W_i\cdot Z_i$.

\subsection{Dependence of the cells}\label{sec:cells}
On compact families of distinct sites the prices and centroids are uniformly Lipschitz in the sites and the $L^1$ distance between the densities just described, with sufficiently small sup norm tolerance. Here is a verification. At the reference law every cell has an interior disk with strict margins to the other sites and the outer circle. The graph of faces in the open disk is connected, as seen by joining interior points by polygonal paths missing intersections of distinct lines. Three winning functions cannot tie along a line since the intermediate slope would have no cell interior. For fixed sites sort the changes in the eight prices and split at a gap at least one seventh of their oscillation. The union with smaller changes cannot lose any volume. On a face across the split a closed subsegment lies inside the disk with strict margins to the other functions. There the union gains at least a constant times the gap capped at a small fixed threshold, by taking a strip on the other side. The reference density has a positive lower bound in this strip. This proves uniqueness modulo constants. Prices with minimum zero are bounded by coercivity uniformly on the family. Subsequence limits and convergence off the tie lines now give continuity at the reference law, also under sup norm perturbations of density. The same disks and subsegments, with slightly smaller margins and the face moved to the perturbed line, work in a neighborhood. Finitely many neighborhoods and splits suffice. The gain estimate then holds also at these perturbed diagrams. At fixed prices a site change of size $d$ affects assignments only in strips of area $O(d)$ by separation. The mass errors including a density change are therefore bounded by $C(d+\|G-\widetilde G\|_1)$. Applying the gain estimate to the price correction proves the asserted bound, including the gauge by the maximum formula. The same strips give the centroid estimate. On the closed disk the reference cells vary in Hausdorff distance at most linearly in the sites. Indeed any violation of the defining inequalities of size at most $s$ can be removed by moving a fraction $O(s)$ towards a strict core point. In particular the maximum violation controls distance to the cell. Its centroid has a disk of uniform radius within the cell, since in each supporting direction the core gives a uniform positive average gap.

Near the regular octagon with reference density, masses and unnormalized moments are $C^{1,1}$ in sites and prices. To differentiate, move each separating line with its normal speed, the change in the score difference divided by site separation, integrated along the active segment with weight $G^0$ or $uG^0$. For a displacement of size $d$, outside $O(d)$ neighborhoods of the endpoints and multiple vertices this strip integration gives the linear part with error $O(d^2)$ by Lipschitz continuity of the weights. The omitted regions have area $O(d^2)$ since no three sites are collinear and the active perimeter intersections are transverse. More explicitly, each bisector near the reference configuration crosses the circle transversely. Along it the other inequalities cut out half-lines with endpoints Lipschitz in the parameters, since triple intersections have determinants bounded away from zero. Intersect with the chord by taking maxima and minima of the endpoints. Empty or vanishing segments give zero, and the segment integrals are Lipschitz even at changes of endpoint. This proves the assertion also at the central junction. The negative price derivative of masses is the weighted graph Laplacian with edge weights the integrals of $G^0$ along the faces divided by site separations. Its quadratic form sums positive weights times squared differences on a connected graph. It is invertible on zero-sum vectors. In a mean-zero price gauge, expanding the mass equations and using the previous Lipschitz bound thus gives differentiability of prices with Lipschitz derivative. We use this gauge for derivatives modulo additive constants.

\subsection{The saddle}\label{sec:saddle}
The isolated equations, with the prime denoting layer time, are
\[
                         X_i'=-J A_i(X).
\]
The two old and new optimal assignments bound the increment of $H$ between the mass pairings of the site increment with the two centroid vectors. Thus its gradient for the mass inner product is $A$. Both $H$ and $\langle X,X\rangle$ are constant along the equations, respectively by skew symmetry and by differentiating rotation invariance of $H$. The equations preserve quarter-turn symmetry by uniqueness.

Set $h=\pi/8$, $C_h=\cos h$, $S_h=\sin h$, $I_k=\int_0^1 r^k g(r)\,dr$, $m_0=I_1/I_0$, and $b=(I_2/I_1)S_h/h$. The regular configuration $Y_i=Q_{2ih}(1,0)$ has $A_i=bY_i$ by sector integration, so rotates at speed $-b$. For alternating displacements
\[
                  W_i=(-1)^i(u Y_i+v JY_i)
\]
the normal speed outward from cell $i$ on the ray of angle $(2i+1)h$ is
\[
 \frac{(-1)^i 2 C_h u r-\dot\ell_i+\dot\ell_{i+1}}{2S_h}
       =(-1)^i\cot(h) u(r-m_0).
\]
Indeed $\dot\ell_i=(-1)^i C_h m_0 u$ makes each integrated speed zero and is the unique zero-sum price derivative. The other bounding ray gives the same speed outward. Summing their radial moments gives
\[
 \dot A_i=(-1)^i b H_r u Y_i,\quad
 b H_r=\frac{2 C_h\cot h}{2h I_1}(I_2-m_0 I_1),\quad
 H_r=\cot^2h\,\big(1-I_1^2/(I_0 I_2)\big).
\]
In the frame rotating at $-b$ the linearized alternating equations are
\[
 u'=-bv,\qquad v'=b(1-H_r)u.
\]
At $q=0$ one has $m_0=3/8$, $I_2/I_0=1/5$, $b=8 S_h/(15h)$ and $H_r>1$. For small $q$ write $\lambda=b\sqrt{H_r-1}>0$. Denote the expanding and contracting displacements $(u,v)=(1,\mp\lambda/b)$ by $W_+,W_-$ respectively.

\subsection{A returning orbit}\label{sec:return}
In the quarter-turn invariant class, take the two representative sites $X_0=a_1 e^{i\alpha}$ and $X_1=a_2 e^{i\beta}$ with $a_1^2+a_2^2=2$. Put $R=a_1^2-1$, $\theta=\beta-\alpha$ modulo $4h$, and $\omega=(\alpha+\beta)/2-h$ with local lifts. In polar variables $(r,\varphi)$ and with $p(\varphi)=\max(|\cos\varphi|,|\sin\varphi|)$, the energy is
\[
 H=\min_\ell {\mathbb E}\max\{a_1 r p(\varphi)-\ell,\ a_2 r p(\varphi-\theta)+\ell\}
\]
where expectation is for $G^0$. This follows from equal prices on each square. It defines a continuous extension to coincident or collapsed squares by sorting the two scores into equal halves, splitting ties if necessary. Differentiating the sites gives
\[
 R'=-4H_\theta,\qquad \theta'=4H_R,\qquad
 \omega'=-H+R\theta'/2 .
\]
Indeed $H_\theta$ is half the pairing of the second rotated radius $JX_1$ with its centroid, the two angular derivatives sum to zero, and $4H_R$ is the difference of radial centroid components divided by the respective radii, first minus second. The weighted mean angular speed is $-H$.

For $R\ge0$ parametrize $a_1,a_2=(1\pm d)/\sqrt{1+d^2}$, $0\le d\le1$. The energy is even in $\theta$ and exchanging squares gives the other half. For $0<\theta<2h$, $d<1$, we have $H_\theta>0$. In fact $2\ell$ is the median of
$r(a_1 p(\varphi)-a_2 p(\varphi-\theta))$, between zero and $a_1-a_2$ by comparison with the symmetric difference using $a_2$ twice. This median is unique since the score difference is continuous on the disk, nonconstant affine on finitely many sectors, and the density is positive inside. The lower bound is strict for $d>0$ since near a bisector a positive region changes sign upon increasing the first radius. Pair $\varphi=\theta\pm u$ for $0<u<2h$. As $p(\theta+u)\le p(\theta-u)$, the second site is chosen at least as often on the plus side where its derivative is $a_2 r\sin u$. For $d>0$, take $u=\theta$ and put $2\ell/r$ strictly between $a_1p(2\theta)-a_2\cos\theta$ and $a_1-a_2\cos\theta$ with $0<r<1$, possible since the latter exceeds $2\ell$. This yields strict preference on a positive-area set by continuity. For $d=0$ take $u$ just above $\theta/2$, giving $p(\theta+u)<\cos u<p(\theta-u)$. This proves the strict derivative assertion.

At $\theta=0$, putting $X=r p(\varphi)$ locally, sorting yields
\[
 H=\frac{\mathbb E X+d\inf_c\mathbb E|X-c|}{\sqrt{1+d^2}}.
\]
Here $\mathbb E X=C_h b$. The angular averages of $p^{-2}$ and $p^{-4}$ are $4/\pi$ and $16/(3\pi)$, respectively, by integrating on $[0,\pi/4]$. At $q=0$ and $c=1/2$, integrating $4r(1-r^2)$ to $c/p$ and averaging gives
\[
 \mathbb E|X-c|=C_h b-c+
 2\left(\frac{2c^3}3\frac4\pi-\frac{c^5}5\frac{16}{3\pi}\right)<.172<b S_h .
\]
Cauchy's inequality gives $H<b$ uniformly on this edge, also for small $q$.

At $\theta=2h$ use the wedge between adjacent sites, with angle $v\in[-h,h]$ measured from the bisector. Write $x=r\cos v$, $y=r\sin v$ and use conditional expectation on the wedge. The half sum and half difference of the two scores give
\[
  H=\frac{C_h b+L(d)}{\sqrt{1+d^2}},\qquad
  L(d)=\inf_c \mathbb E |d C_h x-S_h y-c|.
\]
The median is unique with null level sets. Hence $L$ is differentiable by squeezing difference quotients using old and new medians (continuous by uniqueness). It is convex by joint convexity before minimization. We give details ensuring a transverse return on the level $H=b$.

First take $q=0$ and $d_0=.28$. Divide the radii into twelve equal bins. Put
\[
 z=(-1,-1,-1,-1,-.49,-.06,1953/9425,.39,.53,.64,.72,.79)
\]
on them. Then $\mathbb E z=0$. For $0\le d\le d_0$ the sign of $h d z/d_0-v$ has mean zero. Pair it with $d C_h x-S_h y-c$ to bound the absolute deviation from below. At zero this gives equality. With $t=h d z/d_0$ the increase in the trial value is the expectation of $r(d C_h\sin t+ S_h(\cos t-1))/h$. Thus for $0<d\le d_0$
\[
 L(d)-L(0)\ge (d/d_0)^2
 \mathbb E r\left[C_h d_0(z-h^2(z_+)^3/6)-S_h h z^2/2\right]>.261 d^2 .
\]
Here $\sin t\ge t$ for $t\le0$, $\sin t\ge t-t^3/6$ for $t\ge0$ in this range and $\cos t\ge1-t^2/2$, by integration. The bin weights for $1,r$ are increments of $2r^2-r^4,4r^3/3-4r^5/5$ respectively. They give $\mathbb E(rz),\mathbb E(rz^2),\mathbb E(r(z_+)^3)$ in $(.13111,.13112),(.17167,.17168),(.07190,.07192)$ respectively. Since $H(0,2h)=b$ in $d,\theta$ coordinates and $b/2<.260$, this gives $H>b$. Under small changes of $q$ adjust the seventh entry continuously to keep the mean zero. The strict coefficient bound persists.

At $d_1=.37$, $q=0$, let
\[
 A=\sqrt{(d_1 C_h)^2+S_h^2},\quad
 \sin\psi=d_1 C_h/A,\quad \cos\psi=S_h/A,\quad 0<\psi<\pi/2 .
\]
Write $U=r\sin(\psi-v)$, $W=r\cos(\psi-v)$, $l=\cot(\psi+h)$, $j=\cot(\psi-h)$, $p_0=j-l$, $k=p_0+(j^3-l^3)/3$. The wedge has $lU\le W\le jU$ and $U>0$ up to the vertex. Its unnormalized mass is $N=h/2$. The median of $U$ is
\[
 t=\sqrt{(p_0-\sqrt{p_0^2-h k})/k}\in(.3270,.3271)<\sin(\psi-h).
\]
Indeed the triangle below this cutoff meets no circular arc and has mass $p_0t^2/2-k t^4/4=h/4$ by integrating $1-U^2-W^2$. Its first moments in $U,W$ are
\[
 B_0=p_0t^3/3-k t^5/5,\quad
 D_0=(j^2-l^2)t^3/6-
 [(j^2-l^2)/2+(j^4-l^4)/4]t^5/5 .
\]
Here $d_1 C_h x-S_h y=A U$ and $x=\sin\psi\,U+\cos\psi\,W$ has mean $b$. The median differentiation above gives $L'(d_1)=C_h\mathbb E[x\,\mathrm{sgn}(U-t)]$. Subtracting twice the lower moments gives
\begin{align*}
 L(d_1)&=d_1 C_h b-2A B_0/N\in(.0723,.0725),\\
 L'(d_1)&=C_h b-2C_h(\sin\psi B_0+\cos\psi D_0)/N\in(.1373,.1375).
\end{align*}
These rational enclosures follow by substitution, using $C_h,S_h=\sqrt{2\pm\sqrt2}/2$ and $3.14159265358<\pi<3.14159265360$. For reproducibility, use the latter interval, enclose each square root of the endpoint arguments between adjacent multiples of $10^{-12}$ by squaring, and retain rational interval operations in the displayed order, computing the cotangents by angle addition. The bound on $\pi$ follows from $\pi/4=4\arctan(1/5)-\arctan(1/239)$ by tangent addition and the first ten terms with alternating next-term bounds from integrating the geometric series. The estimates give $H(d_1,2h)-b<-.0013$ and
\[
 L'(d)\le L'(d_1)< b d_0/\sqrt{1+d_0^2}\qquad(d_0\le d\le d_1).
\]
These strict inequalities persist at small $q$ by continuity of the median and the integrals. Thus $C_h b+L(d)-b\sqrt{1+d^2}$ has exactly one zero $d_*$ in $[d_0,d_1]$, with negative derivative.

Consequently within $|R|\le 2d_1/(1+d_1^2)$ the level $H=b$ consists of two loops through the saddle. For $0<d<d_*$ exactly one angle in $(0,2h)$ and its reflection occur. They approach $2h$ at zero and meet at the transverse turn $d_*$. The second loop comes from exchanging the squares. The boundary at $d_1$ and the edge $\theta=0$ are excluded. The field is nonzero on each loop away from the saddle, by the strict angular derivative or the transverse turn, so each compact arc away from the saddle has finite traversal time (use a coordinate with derivative bounded away from zero in each local chart).

Near the saddle take linear coordinates $a=(a_u,a_s)$ in $(R,\theta-2h)$ using the two columns $(2,2\lambda/b),(2,-2\lambda/b)$ from $W_+,W_-$. For varying scale first divide sites by $\langle X,X\rangle^{1/2}$. The isolated unit-scale equations have linear part $(\lambda a_u,-\lambda a_s)$ with $O(|a|^2)$ remainder. In these coordinates $H-b=c\,a_u a_s+O(|a|^3)$ with $c\ne0$ and derivative error $O(|a|^2)$, since the shape equations are a nonsingular constant skew matrix times the energy gradient and the field has Lipschitz derivative. Thus on the level, in the sector $|a_s|\le |a_u|$ one has $|a_s|\le C|a_u|^2$, and for each sufficiently small nonzero $a_u$ there is exactly one such point by opposite signs at $a_s=\pm |a_u|$ and strict monotonicity. The exchanged assertion holds in the other sector. On the outgoing branch $a_u'=\lambda a_u+O(a_u^2)$, so backward decay is at least at rate $\lambda/2$. Integrating the logarithmic equation then gives a finite nonzero limit of $e^{-\lambda t}a_u(t)$ at $-\infty$. The incoming branch has the reversed assertion for $a_s$. Also $\omega'+b=O(|a|)$ on both branches. Thus each loop is an orbit returning to the rotating regular octagon, with well-defined asymptotic phases. The family of all its configurations, both loops and all rotations including the saddle, is compact with sites separated by a fixed positive distance.

\subsection{Perturbed motion over logarithmic times}\label{sec:log}
Throughout, $\varepsilon>0$ is small, and $\mathcal L$ in estimates denotes a factor bounded by $C(1+\log(1/\varepsilon))^C$ which can change at each occurrence. Constants may depend on the fixed $q$, further fixed parameters specified below and a fixed horizon multiplier $A_0$, independently of the number and indices of layers and all admissible approximations. We use
$0\le\tau\le A_0\log(1/\varepsilon)$, possibly stopped earlier. For a Lipschitz quarter-turn symmetric path starting in the compact family, assume a velocity error at most $C\varepsilon^{.98}$ almost everywhere from the isolated equations up to first exit from a small fixed neighborhood. Then the path stays $o(1)$ from the family and
\[
       \int \max_i |A_i(X)-bX_i|\,d\tau\le C_{A_0}.       \tag{1}
\]
Indeed the two invariants vary by at most $\mathcal L\varepsilon^{.98}$ by bounded gradients. The scale thus differs from one by that amount and, by homogeneity, the normalized energy differs from $b$ by the same bound. The compact level description and boundary exclusions prevent exit. Normalization changes the shape equations by $O(\mathcal L\varepsilon^{.98})$.

In a fixed small square $|a_u|,|a_s|\le r_*$, integrate the unstable equation backward from each visit's end and the stable equation forward from its start. The exponential kernels have integral at most $1/\lambda$. Thus the integral of $|a|$ per visit is bounded by $C r_*+C\mathcal L\varepsilon^{.98}$ after absorbing $Cr_*\int|a|$ from the remainders. The faces $|a_u|=r_*$ are strictly outgoing and $|a_s|=r_*$ strictly incoming, with corners excluded by the level description. Entry points are $O(\mathcal L\varepsilon^{.98})$ from the exact stable intersections, since the energy derivative in $a_u$ there has size at least $c' r_*$. Comparison with the isolated incoming orbit gives a visit of duration at least $c''\log(1/\varepsilon)$ unless truncated. In detail the initial part stays inside by strict inward speed and separation from outgoing faces, and thereafter the isolated path has a fixed margin to all faces. The comparison error is at most $C\mathcal L\varepsilon^{.98}\exp(Ct)$ at elapsed time $t$ while inside, which preserves the margin for small $c''$. Hence there are boundedly many visits including initial and final pieces. Outside the square durations are uniformly bounded. Otherwise limiting initial configurations on the compact level outside the square would have isolated trajectories avoiding its interior for arbitrarily long times by continuous dependence, contradicting their finite return. Since the integrand in (1) is bounded outside and $O(|a|+\mathcal L\varepsilon^{.98})$ inside, the claim follows.

\section{Layers in a ball}\label{sec:stack}
Fix $100<B<200$ with $qB^3<1$. We will choose $q,B$ more precisely in Section~\ref{sec:signal}. Put
\[
 a_0=\varepsilon^{1.04},\qquad \gamma=\varepsilon^{100},\quad
 h_j=\gamma^2 q^{j-1},\quad r_j=\sqrt{2h_j},\quad
 w_j=B^{j-1},\quad d_j=r_j/w_j,\quad \tau_j=w_j t .
\]
The letter $h$ without an index continues to mean $\pi/8$. Use $n\ge2$ layers. In the physical ball the mass $m_j$ of layer $j$ is the $\mu$-mass between depths $h_{j+1}$ and $h_j$, where depth is $s=1-x_3$. In particular $m_j$ is comparable to $h_j^2$, by integrating the area $\pi(2s-s^2)$. Reserve the rest for a base of depths above $h_1$ in numerical value and a top cap of depths less than $h_{n+1}$.

On the dual side start the base mass uniformly on the unit ball about zero. The layer heights satisfy
\[
 z_1=\varepsilon^{-200},\qquad
 z_j-z_{j-1}=\frac{2}{\varepsilon w_j}\quad(2\le j\le n),
 \qquad z_{n+1}-z_n=\varepsilon^{-200}.
\]
They are bounded independently of $n$ for fixed $\varepsilon$. In layer $j$ split the mass equally into eight tagged populations. Each is uniform on the product of the horizontal disk of radius $a_0d_j$ centered at $d_j X_{j,i}(0)$ and the vertical interval about $z_j$ of half-length $\gamma/w_j$. The configurations are in the family of Section~\ref{sec:return}. The top mass is uniform in the disk of radius $d_n$ about the axis times the interval of half-length $\gamma/w_n$ about $z_{n+1}$. Vertical intervals are disjoint. The densities in layer $j$ are bounded by
\[
           C h_j w_j^3/(\gamma a_0^2),
\]
and for the top the last bound at $n$ suffices. Since $qB^3<1$, the total initial density is uniformly bounded in $n$. All these statements concern actual volumes, even for the last layer.

\subsection{A regularized evolution}\label{sec:flow}
At mesh times separated by $\kappa^2$, convolve the current law with a nonnegative smooth radial probability kernel of radius $\kappa$ obtained by dilation of one fixed kernel. Take the optimal map $T$ from the convolved law to $\mu$, extended as the almost everywhere defined gradient of the restricted conjugate in Section~\ref{sec:potential}. Until the next mesh time use the frozen velocity
\[
                         -J(T*\mathrm{kernel})(y).
\]
Its norm is at most one, it is horizontal, smooth and divergence free by symmetry of the Hessian of the smoothed conjugate, and its Lipschitz constant is at most $C/\kappa$. The convolution-gradient identity follows by integration by parts on lines. Compose the resulting flows indefinitely. Volume and the vertical coordinate are preserved. The labels are the initial particles, with the given probability law and tags. At each mesh time augment them by an independent kernel displacement $\zeta$ and keep
$x=T(y_{\rm mesh}+\zeta)$ assigned until the next mesh point. This gives the physical marginal exactly throughout. Expectations given a particle mean integration in this displacement. When two times are compared the displacements can be drawn independently even within one step.

For each fixed $n,\varepsilon$ choose $\kappa>0$ so small that
\[
 C\kappa\le\gamma^2 r_n,\qquad
 \kappa+\kappa^2\le\gamma^2 h_{n+1}/w_n ,
\]
using the Lipschitz constant above in the first bound. In layer $j$ write
\[
 U=x_h/r_j,\qquad V=y_h/d_j,\qquad
 X_{j,i}=\mathbb E(V\mid\text{tag }i,\text{layer }j).
\]
Expectations and integrals within a layer are normalized to probability. Then
\[
 \frac{dV}{d\tau_j}=-J\mathbb E(U\mid\text{particle})+O(\gamma^2),
 \qquad \|\mathrm{density}(V)\|_\infty\le C a_0^{-2}.                \tag{2}
\]
Indeed the normalized velocity changes from the assigned average by at most $C\kappa/r_j$. Integrate the preserved density bound over the vertical interval, scale by $d_j^2$ and divide by $m_j$ for the second assertion. The almost everywhere velocity relation suffices by integration along trajectories. The flows respect quarter turns including their action on tags. At fixed mesh parameters, tagged trajectories depend continuously on the initial angles over finite times. In fact, at each step common compact support and narrow convergence give uniform convergence of restricted conjugates by Section~\ref{sec:potential}. Convolution with the derivative of the fixed kernel gives uniform convergence of velocities on compact sets. Continuous dependence of trajectories and induction over the finite number of steps prove the claim.

\subsection{Location of cuts}\label{sec:cuts}
All the following estimates hold on fixed logarithmic horizons as in Section~\ref{sec:log}, in each layer's own time. When a fixed number of finer neighbors are needed, we first use a correspondingly larger fixed horizon for their preliminary estimates. This convention never requires a bound on the number $n$.

Call labels in layers $\ge j$ and the top the upper group at cut $j$ (only the top at $n+1$). For $1\le j\le n$, up to $\tau_j=A_0\log(1/\varepsilon)$ all these labels are assigned to depths at most $h_j(1+\mathcal L\varepsilon)$, and the lower group to depths at least $h_j(1-\mathcal L\varepsilon)$. The errors at cut 1 are at most $\mathcal L\gamma$ in relative units, as are those at cut $n+1$ on the last layer's horizon. On the horizon of $j$ all its upper particles have $|y_h|\le C_0(1+A_0\log(1/\varepsilon))d_j$ for a fixed sufficiently large $C_0$.

To see this, assume the horizontal bounds at a mesh point for all cuts still within their time limits. These cuts form an initial segment, including $n+1$ when $n$ is active. Use contact monotonicity for augmented positions. For a reversed pair of depths $s_H\ge h_j\ge s_D$ with $H$ upper and $D$ lower, a strict violation on either side guarantees a counterpart by equality of the cap and upper masses, with boundary cases obtained by closure. At the first cut use $|y_h|\le1+t$ on the base. At subsequent cuts take them in increasing order. The preceding lower exclusions force $D$ into layer $j-1$, since $h_{j-1}\gg h_j$ with fixed small $q$. The vertical separations are at least half the indicated gaps. Hence for $2\le j\le n$
\[
 s_H-s_D\le \mathcal L\varepsilon r_{j-1}(\sqrt{s_H}+\sqrt{s_D}),
\]
by $|x_h|\le\sqrt{2s}$ and $w_j d_{j-1}=B r_{j-1}$. The augmentation errors obey the same bound. At the first and last cuts replace $\varepsilon r_{j-1}$ by $\varepsilon^{200}$ and $\varepsilon^{200}d_n$, respectively. Dividing by the sum of square roots proves both depth bounds, using $\varepsilon^{200}/r_1=O(\gamma)$. Thus throughout each step the horizontal speed of every upper particle of an active cut $j\le n$ is bounded by $2r_j$ by (2) in unscaled units. These bounds hold on closed particle supports by continuity from full measure. Integration from the initial time proves the assumed horizontal bounds with room, by induction on mesh points. No constraint on an inactive cut was used.

At a mesh point decompose the inverse potential on the ball into the maximum of branches made from contact planes for each layer, base and top. The closed supports for the tagged optimal assignments supply these planes and project together onto the whole ball. In layer $j$ subtract $z_j x_3$ from the branch, evaluate at $(r_j u,1-h_j)$ and divide by $d_j r_j=2h_j/w_j$, extending the maximum of planes to all $u$. Subtract a constant to give mean zero on $D/4$, and denote the result by $p_j$. The functions $p_j$ are convex and $\mathcal L$-Lipschitz. For $0\le s\le3h_j$ replacing the residual branch by this planar expression with its scalar restored costs $O(\gamma)$ in these units, since the remaining vertical slopes are bounded by $2\gamma/w_j$. On each assignment in layer $j$ we thus have
\[
 p_j(U)+p_j^*(V)-U\cdot V\le C\gamma,\qquad
 p_j^*(v)=\max_{u\in2D}(u\cdot v-p_j(u)).                         \tag{3}
\]
Indeed the augmented slope at contact differs from the current $V$ by $O(\gamma)$, and $|U|\le1+\mathcal L\varepsilon$. These estimates hold also between mesh times with the frozen branches. They hold on closed joint supports by continuity of the inequalities.

\subsection{Projected cap formula}\label{sec:cap}
For $2\le j\le n$ define
\[
 R_j(u)=\big[1-|u|^2+\varepsilon(p_j(u)-(B/q)p_{j-1}(\sqrt q\,u)-k_j)\big]_+,
 \qquad \int R_j\,du=\pi/2 .                                      \tag{4}
\]
Use $R_1=R_{n+1}=(1-|u|^2)_+$. The scalar $k_j$ exists uniquely by strict decrease at positive integrals, continuity and the limits at infinity. It is $O(\mathcal L)$ by comparison on $2D$ and the linear growth bound outside. The density of the $U$ marginal in layer $j$ differs by at most $\mathcal L\gamma$ in sup norm from
\[
             G_j(u)=\frac{R_j(u)-qR_{j+1}(u/\sqrt q)}M .           \tag{5}
\]
Both are supported on $2D$.

Here are details of this expansion. In the strip $|s/h_j-1|\le\mathcal L\varepsilon$ containing the cut, only layers $j,j-1$ can occur by the two neighboring exclusions, using the next horizon if needed. The branch difference is strictly decreasing with depth by separation of vertical slopes. The residual-slope calculation above applies to both branches there. Dividing the difference by $(z_j-z_{j-1})h_j$ yields
\[
  1-s/h_j+\varepsilon(p_j(u)-(B/q)p_{j-1}(\sqrt q\,u))+
       \text{constant}+O(\mathcal L\gamma),
\]
since $d_{j-1}r_{j-1}/(d_j r_j)=B/q$. In the central column there is a switch within the strip by the cut exclusions (or take limits of full-measure columns). Hence the constant is $O(\mathcal L\varepsilon)$. Enlarge the strip by a fixed factor if necessary. The zero of this comparison is within it for all $|u|\le2$ using the affine-plane extensions, even when the physical column starts below that zero. Within the ball one of the two branches is maximal on this strip, and outside the strip the upper or lower group is forced by the cut. The top of the ball has depth $(1-\sqrt{1-2h_j|u|^2})/h_j=|u|^2+O(h_j)$ in height units. Thus the projected upper length divided by $h_j$ is the indicated positive part up to $\mathcal L\gamma$, initially with the unknown constant. Its integral is $\pi/2+O(h_j)$ by the actual cap volume in units $r_j^2 h_j$. A fixed central disk remains active, so replacing the constant by $-\varepsilon k_j$ costs at most $\mathcal L\gamma$ in height. The two terminal formulas follow directly from the sharper cut estimates. Subtraction of successive cap heights and normalization prove (5), since the corresponding exact mass in these units is $M+O(h_j)$ before division by the ball volume.

Let $D_j=\{R_j>0\}$. Its polar radius is $1+O(\mathcal L\varepsilon)$ in Lipschitz norm, by the strictly decreasing quadratic part near the rim and the Lipschitz bound on the perturbation. The inner cap is contained in $D/4$ for small fixed $q$. In particular $G_j$ is a probability density, is uniformly Lipschitz and is comparable inside $D_j$ to the distance to its boundary. It differs from $G^0$ in sup norm by at most $\mathcal L\varepsilon$ and
\[
                     |Ju\cdot\nabla G_j(u)|\le\mathcal L\varepsilon
                     \quad\text{almost everywhere}.              \tag{6}
\]
Indeed the quadratic terms are radial and the zero sets at the rims are curves of area zero. We will differentiate only the explicit approximation (5) in space.

\subsection{Time differences and the vanishing edge}\label{sec:increments}
Compare two times indexed by $0,1$ at distance $s$ in layer units, using the same particle labels. Write $\Delta$ for final minus initial, with $p_0,p_1$ denoting the endpoint potentials of layer $j$ whenever that layer index is suppressed. In the next display only, write $p^{(b')}$ for the potential at endpoint $b'$. Put $W_j=\int |U_1-U_0|$ and let $D_j^*$ be the sum over $(b',c')=(0,1),(1,0)$ of
\[
            \int \big(p^{(b')}(U_{c'})+(p^{(b')})^*(V_{b'})-U_{c'}\cdot V_{b'}\big).
\]
All losses are nonnegative. Subtracting the two diagonal losses (3) gives
\[
 D_j^*\le Cs W_j-\int\Delta p_j\Delta G_j+\mathcal L\gamma,          \tag{7}
\]
since $|\Delta V|\le Cs$ and the density replacements cost $\mathcal L\gamma$.

We claim the unweighted estimate
\[
 \|\Delta p_j\|_{L^2(D_{j,0}\cup D_{j,1})}^2
          \le\mathcal L (D_j^*+s^2+\gamma).                        \tag{8}
\]
To verify it, let $f=p_1-p_0$. At $u=U_0$ take $E(u)$ to be the minimum of the loss for $p_1$ at $U_0$, that is $p_1(u)+p_1^*(V_1)-u\cdot V_1$, over the compact support of the paired variables above $U_0=u$. On the missing fibers put a large $\mathcal L$ dominating the needed differences. This is measurable by compact projection of sublevel sets. Then $\int E G_{j,0}\le D_j^*+\mathcal L\gamma$ by (5). At the minimizing pair test $p_1$ at $u+h'\xi$ using $V_1$, and $p_0$ at $u-h'\xi$ using $V_0$ and (3). For every unit $\xi$, $|h'|\le1/4$, $u$ in the first domain, this gives
\[
 f(u)-f(u+h'\xi)\le p_0(u+h'\xi)+p_0(u-h'\xi)-2p_0(u)
                    +Cs|h'|+E(u)+C\gamma.
\]
On a segment $[v,w]$ inside that domain integrate in its direction, with either sign of $h'$. The left side telescopes to $h'(f(v)-f(w))+O(\mathcal L |h'|^2)$ by Lipschitz continuity. The second difference integrates to $O(\mathcal L|h'|^2)$ by the same endpoint calculation. Taking $|h'|=(\int_{[v,w]}(E+\gamma))^{1/2}$, using the trivial bound if this exceeds $1/4$, yields
\[
        |f(v)-f(w)|^2\le\mathcal L\left(s^2+\int_{[v,w]}(E+\gamma)\right).
\]
A zero length segment is immediate. On $D/4$ average in both endpoints. The segment integral is controlled by the ordinary area integral there, by writing its points as $(1-t)v+tw$ and changing $v$ for $t\le1/2$, $w$ otherwise. The density is bounded below there and the gauge has zero average. This proves the interior estimate. On each ray from zero take the inner endpoint at radius averaged between $1/8$ and $1/4$, and integrate the outer endpoint from $1/4$ to the rim. The length of outer endpoints beyond any integration point at radius $r$ is at most $C G_{j,0}(r\xi)$ by the distance comparison. The polar Jacobian is bounded below on $r\ge1/8$. This proves (8) on the first domain, and interchange gives the second.

In (4) the difference of positive parts equals the argument difference times a weight in $[0,1]$, zero off the union of the domains and one on $D/4$. Equal masses show $\Delta k_j$ is the corresponding weighted average of $\Delta p_j-(B/q)\Delta p_{j-1}(\sqrt q\,\cdot)$. The latter lower-layer argument stays in its central disk. Thus (5), (8), and the fixed time ratios give
\begin{align}
 \|\Delta G_j\|_2&\le\mathcal L\varepsilon
          \sum_{|i-j|\le1}(D_i^*+s^2+\gamma)^{1/2},                 \tag{9}\\
 D_j^*&\le Cs W_j+\mathcal L\varepsilon
          \Big(s^2+\sum_{|i-j|\le1}D_i^*\Big)+\mathcal L\gamma .    \tag{10}
\end{align}
For (10) use (7) and (8) since the density difference is supported on that union. We omit missing neighbors. All $W_i$ are bounded and $D_i^*\le\mathcal L$. For $s\le1$, iterating (10) 35 times gives
\[
 D_j^*\le\mathcal L(s+\varepsilon^{30}),\qquad
 \|\Delta G_j\|_2\le\mathcal L\varepsilon(s+\varepsilon^{30})^{1/2}.
                                                                    \tag{11}
\]
Indeed a time difference in these finitely many layers is at most $B^{36}s$, so its square is bounded by a fixed constant times $s$. The final remainder is at most $\mathcal L\varepsilon^{35}$. A horizon enlarged by $B^{40}$ in the cut estimates suffices. These estimates make no assumption of concentration.

\subsection{A gain at short times}\label{sec:gain}
Define the first absolute moment about the tag means by
\[
                 F_j=\sum_i\int_{\mathrm{tag}\ i}|V-X_{j,i}|.
\]
For $\varepsilon^{10}/4\le s\le 2\varepsilon^{1.25}$, if $F_j$ at the earlier time is at most $\varepsilon^{.99}$, then
\[
 W_j\le\mathcal L\varepsilon^{.08},\qquad
 D_j^*\le\mathcal L s\varepsilon^{.08}.                             \tag{12}
\]
Fixed multiples in the range of $s$ are harmless. To see this let $\ell=\varepsilon^{.91}$. At the earlier time the mass outside the eight $\ell$-disks about the tag means is at most $F_j/\ell$. For the others $V_1$ lies in the corresponding $2\ell$-disks around those same centers. Both $U_0,U_1$ are approximate subgradients of the convex $2$-Lipschitz function $p_1^*$ at $V_1$ by the two losses, whose integrated sum is bounded by $D_j^*+C\gamma$. Comparing on either side in each coordinate, the absolute component difference times $h'>0$ is bounded by the central second difference with step $h'$ plus the two losses. Over each disk this second difference integrates to at most $C\ell(h')^2$ by the line calculation above. The density bound in (2) therefore gives
\[
 W_j\le C F_j/\ell+C\ell a_0^{-2} h'+ C(D_j^*+C\gamma)/h'.
\]
Use (11) for the last bracket of (10), obtaining $D_j^*\le Cs W_j+\mathcal L\varepsilon s+\mathcal L\varepsilon^{30}$. Taking $h'=C_0s$ with a sufficiently large constant absorbs the $W_j$ term. Both $.99-.91$ and $.91-2.08+1.25$ equal $.08$, proving (12). Without concentration, for $0\le s\le C\varepsilon^{10}$ the same argument over the entire disk of radius $\mathcal L$ containing the particles with $h'=\varepsilon^6$ gives
\[
                         W_j\le\mathcal L\varepsilon^3 .             \tag{13}
\]
These estimates allow any pairing of the two displacements with the same underlying particles and the prescribed time marginals.

For later pairings involving three times within a span $s\in[\varepsilon^{10}/4,1]$ we record a domain detail. By (8),(11) and Lipschitz continuity, any such potential difference has sup norm at most $\mathcal L s^{1/4}$ on its two domains. Indeed a value of size $d$ persists at half size on an intersection of area at least $c(d/\mathcal L)^2$ by the uniform Lipschitz radial graphs, reducing the radius by a fixed factor if needed. From (4) at the larger radius and the average formula for $\Delta k_j$, the radii thus change by at most $\mathcal L\varepsilon s^{1/4}$. Reflect a possible extra radial strip from the third domain across the rim of the second domain at fixed angle. The area ratio is bounded and the $L^2$ error by Lipschitz continuity is at most $\mathcal L(\varepsilon s^{1/4})^{3/2}\le \mathcal L\varepsilon^{1/4}\sqrt s$. Thus (8) on the extra domain costs at most this additive error in norm. This also applies when comparing neighboring layers with fixed time ratios.

\section{Confinement of all eight populations}\label{sec:packets}
We show that over every fixed logarithmic horizon the centers follow the centroid equation for (5) with error $O(\varepsilon^{1.04})$. Work first in a single layer, suppress $j$, and write $P=P_{X,G}$, $A_i=A_i(X,G)$, $A_i^0=A_i(X)$ and $Z_i=\mathbb E(U\mid\mathrm{tag}\ i)$. By (2), $X_i'=-JZ_i+O(\gamma^2)$. Until a first stopping time assume
\[
 F\le\varepsilon^{.99},\qquad |V-X_i|\le\sigma\quad\text{on tag }i,
 \qquad X\ \text{in a fixed small neighborhood of the loop family}.   \tag{14}
\]
The fixed small $\sigma>0$ will be chosen below, independently of $\varepsilon$ and the horizon. The assumptions hold initially with room. We use continuous particle positions and their closed supports in this condition.

\subsection{Static comparison}\label{sec:static}
Put $\eta=F+\varepsilon^{30}$ and write $D_j$ for the current outer domain. We first prove
\begin{align}
 \max_i|Z_i-A_i|+\|p-P\|_{L^1(D_j)}
         +\int G|\nabla(p-P)|&\le C\eta,\notag\\
                       \|p-P\|_{L^2(D_j)}&\le C\eta^{2/3}.          \tag{15}
\end{align}
At $U$ the slope $V$ satisfies (3). Compare with the exact gradient of $p$ by central second differences of step $\sqrt\gamma$ as in Section~\ref{sec:gain}. The bounded density of $U$ and the $\mathcal L$ Lipschitz bound give
\[
                    \int |V-\nabla p(U)|\le\mathcal L\sqrt\gamma .
\]
Write $p=\max_i p^{(i)}$ by grouping contact planes by tag. Each $p^{(i)}-X_i\cdot u$ is convex and $(\sigma+C\gamma)$-Lipschitz, since all its slopes come from those particles. At a differentiability point of $p$ its winning tag is unique by separation. The total mass where the assigned tag disagrees with this winner is at most $\mathcal L\sqrt\gamma$ by the last inequality. Hence for the winning sets $E_i$ in $D_j$,
\[
        \int_{E_i}G=m+O(\mathcal L\sqrt\gamma),\qquad
        \sum_i\int_{E_i}G|\nabla p-X_i|\le C\eta .                  \tag{16}
\]
Here and below replacement by $G$ for bounded spatial integrands costs at most their bound times $\mathcal L\gamma$.

Each $E_i$ has a core ball about $c_i$ with a fixed positive margin to other functions and to the outer circle. Indeed as $\sigma,\varepsilon$ tend to zero the normalized branch offsets are bounded, since each tag wins somewhere in $2D$ and slopes there are bounded. Every limit is the equal-mass affine diagram by (16) and Section~\ref{sec:cells}. Its strict cores persist on a neighborhood, giving uniformity by compactness. Along any ray from $c_i$ a difference $p^{(i)}-p^{(k)}$ reaching zero before the rim has a strictly negative derivative bounded away from zero along that ray almost everywhere. Its average slope up to the zero is at most a fixed negative constant by the margin and bounded diameter, and every slope differs from the affine one by at most $2(\sigma+C\gamma)$. Thus the winning interval is initial. Along these rays the outer domain too is an initial interval, with $G$ comparable to remaining length to its endpoint. Indeed the origin-based graph is a small Lipschitz perturbation of the unit circle, and near it distance from zero has strictly positive radial derivative on every ray from $c_i$, uniformly since $|c_i|$ is bounded away from one. The inner region has a positive lower bound for $G$ away from the rim.

Choose $k_i$ so that $f_i=p^{(i)}-X_i\cdot u-k_i$ has average zero on the core. On half the core,
\[
                        |f_i|+|\nabla f_i|\le C\eta
\]
where the slope bound applies also to supporting slopes. Indeed (16) controls the integral of $|\nabla f_i|$ on the core. The integral of $|f_i|$ is bounded by the same quantity times a constant by averaging the segment estimate $|f_i(v)-f_i(w)|\le\int_{[v,w]}|\nabla f_i|$ for almost all endpoint pairs, as in (8). For this use, almost all such segments avoid the nondifferentiability set up to line measure zero by the same endpoint substitution. Convexity bounds upper values on a slightly smaller ball by averaging on small balls. A larger negative value in the interior would force negative values of comparable size on the ball of midpoints between that point and a small ball of bounded upper values. This gives the two-sided interior bound and testing on a further fixed margin controls slopes. A supporting plane there implies $f_i\ge-C\eta$ on $2D$. Integrating the derivative from half the core to the exit of $E_i$ gives
\[
                            \int_{E_i}|f_i|\,du\le C\eta.
\]
Indeed after each derivative the available length is at most $CG$ at that point, and outside half the core the polar Jacobians about $c_i$ are bounded above and below. The argument uses almost all rays by polar integration.

Compare now to $\widetilde P=\max_i(X_i\cdot u+k_i)$. The affine margins persist on the half cores by the small branch Lipschitz errors and the definition of $k_i$. On a winning ray for $i$, each competing affine function which beats $i$ does so on a terminal interval of the ray within $E_i$, with gap growing from zero at speed at least a fixed constant. Its gap is at most $|f_i|+C\eta$ by the global lower bound for the competing remainder. At the interval midpoint the gap therefore controls the interval length. The $G$ mass along the interval, including the bounded polar factor, is at most this length times $CG$ at the midpoint. Because $G$ there is bounded by $C$ times its value at every earlier radius, the mass is bounded by
\[
      C\eta+C\int_{\text{ray in }E_i\ \text{outside half core}}
                               G|\nabla p-X_i|\,dr .
\]
Summing and integrating gives $O(\eta)$ mass of changed winners. Thus the affine offsets give mass errors $O(\eta)$, and differ from those of $P$ by $O(\eta)$ modulo a scalar by the strip argument in Section~\ref{sec:cells} (closeness follows first by compactness). Moreover $-C\eta\le p-\widetilde P\le f_i$ on $E_i$. The $L^1$ estimate and the common average gauge on $D/4$ fix the scalar to this accuracy. Strip bounds, (16) and the assigned-tag comparison give the centroid and weighted gradient bounds in (15). Finally the functions have bounded Lipschitz constants under (14). A sup value $d$ persists at half size on area at least $c d^2$ after adjustment of constants as in Section~\ref{sec:gain}. Thus $\|p-P\|_\infty\le C\eta^{1/3}$ on the domain, giving (15). On the union with any other outer domain the $L^2$ bound costs an extra $\mathcal L\varepsilon^{3/2}$ by the same radial reflection as before.

\subsection{Relative energy}\label{sec:energy}
Define
\[
 \mathcal C=\int V\cdot U,\quad \mathcal C_d=\langle X,A\rangle,\qquad
 E=\mathcal C-\mathcal C_d-\frac b2\sum_i\int_{\mathrm{tag}\ i}|V-X_i|^2 .
\]
For sufficiently small $\sigma$ there are positive constants with
\[
                   cF-\mathcal L\gamma\le E\le CF+\mathcal L\gamma. \tag{17}
\]
In fact (3) makes the correlation maximal up to $O(\gamma)$ for the given marginals. Replacing the projected marginal by $G$ costs at most $\mathcal L\gamma$ in the maximum, by retaining the common density and pairing the residual masses independently. Replacing particles by their means gives the upper bound. For the lower bound, in each tag couple the particle and the discrete cell of $G$ by their conditional product law times
\[
       1+c_0(\mathbf n-\mathbb E_i\mathbf n)\cdot\Sigma_i^{-1}(U-A_i),
 \qquad \mathbf n=(V-X_i)/|V-X_i|
\]
with zero direction at equality. Here $\mathbb E_i$ is the within-tag average and $\Sigma_i$ the conditional covariance of the cell. Its least eigenvalue is uniformly positive by the core ball and a density lower bound there. Small fixed $c_0>0$ gives a nonnegative joint density preserving both marginals. Integrating first in the cell adds $c_0\int_{\mathrm{tag}\ i}|V-X_i|$ to the weighted product correlation, since the centered displacement has zero mean. Take $b\sigma/2<c_0/2$.

For increments of length $\varepsilon^{10}/2\le s\le2\varepsilon^{10}$ in this layer,
\begin{align}
 E_1-E_0&\le\int(p_0-P_0)\Delta G
       +Cs\left(\max_i|A_i^0-bX_i|+\mathcal L\varepsilon\right)
                      \eta\big|_{\tau_0}+s\mathcal L\varepsilon^2 .   \tag{18}
\end{align}
The coefficient and $\eta$ here are both taken initially. To prove this, the initial contact inequality gives
\[
 \Delta\mathcal C\le\int p_0\Delta G+\int\Delta V\cdot U_1+\mathcal L\gamma .
\]
In the velocity term integrate $V'$ in time. Replacing $U_1$ by the current $U$ costs $s\mathcal L\varepsilon^3$ by (13) and bounded velocities. The resulting integral is $O(s\gamma^2)$ by (2) and skew symmetry after averaging over the displacement. Conversely the final discrete potential inequality tested on the initial discrete plan gives
\[
             \Delta\mathcal C_d\ge\int P_1\Delta G+\langle\Delta X,A(0)\rangle ,
\]
where $A(0)$ denotes the increment's initial centroids. Replacing $P_1$ by $P_0$ costs at most $C(s+\|\Delta G\|_1)\|\Delta G\|_1\le s\mathcal L\varepsilon^2$ by (11) and Section~\ref{sec:cells}. Expand the variance as $\int|V|^2-\langle X,X\rangle$ and use (13) again to replace the assigned velocities in the integrated linear terms by the initial ones. Up to $\mathcal L\varepsilon^2$ after division by $s$, the remaining terms are, at the initial time,
\begin{align*}
 \langle A,JZ\rangle + b\int V\cdot JU-b\langle X,JZ\rangle
   &=\langle A-bX,J(Z-A)\rangle\\
   &\quad+b\left(\int V\cdot JU-\langle X,JA\rangle\right).
\end{align*}
The first term is controlled by (15) and $|A_i-A_i^0|\le\mathcal L\varepsilon$. In the parentheses use the integrated approximate gradient bound preceding (16) to get
\[
 \int G\nabla(p-P)\cdot Ju+O(\mathcal L\sqrt\gamma)
     =-\int(p-P)Ju\cdot\nabla G+O(\mathcal L\sqrt\gamma).
\]
There is no boundary term since $G$ is compactly supported and Lipschitz. Now (6) and (15) give (18).

\subsection{Summing the interface terms}\label{sec:work}
We claim that on (14)
\[
 E(t)\le E(0)+\mathcal L\varepsilon^\beta+
 C\int_0^t\big(\max_i|A_i^0-b X_i|+\mathcal L\varepsilon\big)\eta\,d\tau ,
                                                                    \tag{19}
\]
where $t$ here is in layer units. We can always take $\beta=1$. If (14) holds also in the adjacent layers over the same physical interval we can take $\beta=1.07$. Missing neighbors impose no condition. No smallness of moments farther away is required.

Split into intervals of length at most one with at most one shorter interval. For a length $s<\varepsilon^{10}$ apply the contact inequality for $\mathcal C$ used in (18) in both time directions. Bounded particle speed gives $|\Delta\mathcal C|\le Cs+\mathcal L\|\Delta G\|_1+\mathcal L\gamma$. The discrete correlation has the same bound by centroid stability, and the variance changes by $O(s)$. Thus (11) gives $|\Delta E|\le\mathcal L\varepsilon^5$. Otherwise subdivide each interval dyadically to mesh in $[\varepsilon^{10}/2,\varepsilon^{10}]$ and sum (18). The ordinary left sums of the coefficient times $\eta$ can be replaced by integrals with error $\mathcal L\varepsilon^2$, since the nominal centroids, centers and $F$ are Lipschitz in time uniformly under (14). It remains to bound the sum with $f=p-P$ against $\Delta G$.

The initial single term on any interval is at most $\mathcal L\varepsilon^{1+.66}$ by (15) on the union and the sup norm bound on $G-G^0$. Inserting a midpoint changes the sum by the integral of the first half's $\Delta f$ times the second half's $\Delta G$. At scale $s$ the latter norm in $L^2$ is at most $\mathcal L\varepsilon\sqrt s$ by (11). For the first factor (8), (11) and the reflection estimate at the end of Section~\ref{sec:gain} give $\mathcal L\sqrt s$ on the needed union, including the discrete change bounded by $C(s+\|\Delta G\|_1)$. The extra cost on the third domain is at most $\mathcal L\varepsilon^{1/4}\sqrt s$ in norm. There are at most $1/s$ terms. This proves the bound with $\beta=1$, since the number of scales and intervals is at most logarithmic in each case.

For the improved estimate, on scales $s\le\varepsilon^{1.25}$, (12), (8), (9) and the three-domain estimate give bounds $\mathcal L\varepsilon^{.04}\sqrt s$ for $\Delta f$ and $\mathcal L\varepsilon^{1+.04}\sqrt s$ for $\Delta G$, respectively. In particular $s^2\le s\varepsilon^{.08}$, and the discrete contribution obeys the first bound by stability. For larger $s$, (15) with the extra strip gives $\|\Delta f\|_2\le\mathcal L\varepsilon^{.66}$ on the needed domains. For each involved potential the corresponding $\Delta p$ is bounded in $L^2$ on its union by $\mathcal L(s+\varepsilon^{.66})$, since $P$ differs from the nominal potential by $\mathcal L\varepsilon$ and the sites move by $O(s)$. The averaging argument in (9) now bounds $\|\Delta G\|_2$ by $\mathcal L\varepsilon(s+\varepsilon^{.66})$. Thus the sum at such a scale is at most
\[
       \mathcal L\varepsilon^{1+.66}(1+\varepsilon^{.66}/s)
                                  \le\mathcal L\varepsilon^{1.07}.
\]
This proves (19), including possible jumps at mesh times, without a derivative of a moving interface.

\subsection{Support control and closure}\label{sec:support}
The centers are Lipschitz in layer time by (2) and the cut bound on $U$, so the line integration rule applies to the paths and to their smooth coordinates on compact charts. By (15) the site equation on (14) differs from the isolated equation by $O(F+\mathcal L\varepsilon)=O(\varepsilon^{.98})$. Thus Section~\ref{sec:log} gives closeness to the family with room and bounds the integral of the coefficient in (19) by a constant independent of $\varepsilon$. Applying (17), (19) with $\beta=1$ and the integral inequality of Section~\ref{sec:analysis} gives
\[
                   F\le C_{A_0}(a_0+\mathcal L\varepsilon)
                                =o(\varepsilon^{.99}).
\]
We must still exclude an individual trajectory reaching $\sigma$.

Let $K_i$ be the closed discrete cell of $X_i$ in $D$ for the nominal law. The sup bound from (15) gives $|p-P_X|\le C\varepsilon^{.30}$ on $D$ and on the $\mathcal L\varepsilon$ thickening containing the assigned $U$, by radial extension with the Lipschitz bounds. For $z=V-X_i$, testing (3) on $K_i$ gives
\[
  \max_{u\in K_i} z\cdot u-z\cdot U+
           P_X(U)-(X_i\cdot U-\ell_i^0)\le C\varepsilon^{.30},
\]
where $\ell_i^0$ is the nominal price. Project $U$ into $D$ at cost $\mathcal L\varepsilon$. By Section~\ref{sec:cells} the last difference controls the distance to $K_i$, whereas the first difference is bounded below by minus $\sigma$ times that distance. For sufficiently small $\sigma$ this implies $U$ is within $C\varepsilon^{.30}$ of $K_i$ and the support-function deficit is at most $C\varepsilon^{.30}$. The same conclusions hold for its conditional average by convexity, since the enlarged cell and the half-space of sufficiently small deficit are convex.

In the frame rotating the relative position by $Q_{b\tau}$, put $Z=Q_{b\tau}z$ (now a single particle vector) and $K=Q_{b\tau}(K_i-A_i^0)$. There is a fixed disk about zero inside $K$. Its Hausdorff change over any interval is bounded by the integral of
\[
                k(\tau)=C\max_i|A_i^0-b X_i|+C\varepsilon^{.98}.
\]
Indeed the rotated sites have speed bounded by this expression up to a constant and the nominal cells and centroids are Lipschitz and rotation equivariant. Thus $\int k\le C_{A_0}$. With $h_K(Z)=\max_{x\in K}Z\cdot x$ we have almost everywhere
\[
 Z'=-J(\xi-b Z)+O(\varepsilon^{.30}),\quad
       \xi\in K,\quad h_K(Z)-Z\cdot\xi\le C\varepsilon^{.30}.         \tag{20}
\]
Here we used the nearest point of $K$ after translating and rotating the conditional average, and the center equation. This point is unique by strict convexity of squared distance and depends continuously on its arguments under Hausdorff convergence of compact convex sets, by taking subsequences.

Suppose a trajectory crosses from radius $\delta$ to $\sigma$ while staying in that strip, for $0<\delta<\sigma$ fixed, to be chosen. Since $Z\cdot\xi\ge c|Z|-C\varepsilon^{.30}$ and $\xi$ is bounded, its angle decreases at speed between $c'/\sigma$ and $C/\delta$ by (20), after reducing $\sigma$ and then $\varepsilon$. Each of the at most seven outward normals of the cutting lines of $K$ has bounded angular speed by the site separation and speed bounds. Take $\sigma$ so small that relative angles decrease at speed at least $c'/(2\sigma)$. The total times when the direction of $Z$ is within $\varepsilon^{.08}$ radians of any such normal have length at most $C_\delta\mathcal L\varepsilon^{.08}$, by counting turns using the upper speed bound.

Outside these times every maximizing point $\zeta$ in $K$ satisfies
\[
                           |\zeta-\xi|\le C_\delta\varepsilon^{.10}. \tag{21}
\]
Here are details covering corners. The unit direction $e_Z=Z/|Z|$ is a nonnegative combination of the active unit outward normals at $\zeta$, including that of the translated disk if active. Indeed the cone they generate is closed because dotting with $\zeta$ bounds the sum of coefficients by a constant times the norm of their sum, by the interior disk. If $e_Z$ were outside, the difference from its nearest point in the cone would have nonpositive dot product with every generator and positive product with $e_Z$ by comparison along line segments and scaling. Adding a small multiple of $-\zeta$ gives a strictly feasible direction of increase, impossible. The coefficients are uniformly bounded by the same interior disk. For each normal the coefficient times the slack at $\xi$ is at most $C_\delta\varepsilon^{.30}$ by (20). If the disk coefficient is at least $\varepsilon^{.08}/4$, its slack is at least $|\xi-\zeta|^2/2$ by the unit circle equation and (21) follows. Otherwise the line normals with positive projection on $e_Z$ supply at least $1-\varepsilon^{.08}/4$ in weighted axial projection. Each has absolute transverse component at least $\sin(\varepsilon^{.08})$. Hence among the lines some coefficient times absolute transverse component is at least $c\varepsilon^{.08}$. The axial displacement is $O_\delta(\varepsilon^{.30})$ by (20). The slack inequality for this line gives transverse displacement at most $C_\delta\varepsilon^{.22}$, proving (21).

The Lipschitz function $h_K(Z)-b|Z|^2/2$ is comparable to $|Z|$ on this strip for small $\sigma$. Its almost everywhere upper derivative is at most
\[
 k(\tau)|Z|+\max_{\zeta\in\arg\max_K Z\cdot x}
                    |(\zeta-bZ)\cdot Z'| .
\]
This follows by separating the change of set and using the one-sided maximum derivative at the fixed set. The second term is $O_\delta(\varepsilon^{.10})$ by (20),(21) and skew symmetry off the exceptional times, and bounded everywhere it is used. Integration gives $|Z|\le C_{A_0}\delta+o_\delta(1)$ by the integral inequality, where the last term tends to zero for fixed $\delta$. Choose $\delta$ small enough and then $\varepsilon$ small enough to rule out reaching $\sigma$. The argument applies on a full-measure set of particles by integration in time, and the bound extends to the support by continuity of the flow. In particular it gives a strict improvement since $a_0<\delta$.

These strict improvements close (14) through the stated horizons, by continuity and the first exit criterion. First do this independently in each layer on horizons with multiplier $B A_0$, using $\beta=1$ and the preliminary cut estimates on finitely enlarged horizons. On the original horizons the two neighbors then satisfy the required bounds. Repeat (19) with $\beta=1.07$ to obtain
\[
 F_j\le C_{A_0}(a_0+\mathcal L\varepsilon^{1.07})\le C'_{A_0}\varepsilon^{1.04},
 \qquad X_{j,i}'=-J A_i(X_j,G_j)+O(\varepsilon^{1.04}).           \tag{22}
\]
All constants are independent of $n$ and of all initial orientations. The prime in (22) refers to $\tau_j$.

\section{Triggering the next layer}\label{sec:signal}
\subsection{First-order equations}\label{sec:first}
All estimates below hold on any prescribed fixed logarithmic horizons, using (22) with enlarged fixed multipliers for neighbors. For $f$ on $D$ put
\[
 [f](u)=\mathbf1_D(u)\left(f(u)-\frac1\pi\int_D f\right)
\]
with zero extension understood. Recall that $M=\pi(1-q^2)/2$ and $P_X=P_{X,G^0}$ for the reference density. From (4), (5) and the sup estimate following (15) we have
\begin{align*}
 G_j &=G^0+\varepsilon f_j+O_{L^1}(\mathcal L\varepsilon^{1.30}),\\
 M f_j(u)&=[P_{X_j}-(B/q)P_{X_{j-1}}(\sqrt q\,\cdot)](u)\\
 &\qquad -q[P_{X_{j+1}}-(B/q)P_{X_j}(\sqrt q\,\cdot)](u/\sqrt q).
\end{align*}
Omit the whole first bracket at $j=1$ and the whole second at $j=n$. Indeed $p_i-P_{X_i}=O(\varepsilon^{.30})$ up to the relevant rims. The branch slopes are now bounded, so $k_j=O(1)$ and $\|G_j-G^0\|_\infty=O(\varepsilon)$. Linearizing the positive part costs $O(\varepsilon^2)$ in $L^1$ since the possible change of active region has width and amplitude $O(\varepsilon)$. Volume fixes the subtracted means to the asserted accuracy. In particular $X_j'=-JA(X_j)+O(\varepsilon)$ throughout.

Near a regular octagon in the central layer this gives more precisely
\begin{align}
 X_j'&=-J A(X_j)-\varepsilon J D_j^{(1)}+O(\varepsilon^{1.035}),\notag\\
 \langle D_j^{(1)},W\rangle&=\int \dot P_{X_j}[W](u) f_j(u)\,du.     \tag{23}
\end{align}
Here $\dot P$ is the reference potential variation with respect to the sites in direction $W$, evaluated off tie lines, using zero-sum prices for derivatives. Additive constants have no effect. To check (23), take the objective of Section~\ref{sec:potential} at the reference density and denote its price Hessian on zero-sum prices by $L_p$ and its mixed derivative from sites to price gradient by $C_p$. They exist with Lipschitz dependence by Section~\ref{sec:cells}. Write $d_p,d_X$ for the price and ordinary site derivatives of $\int P f_j$ with the prices independent, keeping $f_j$ fixed. The changes of prices are $O(\varepsilon)$, so using old cells to integrate the perturbation in the mass and moment equations costs $O(\varepsilon^2)$ by the strip bound and the sup bound on density change. The remaining density error costs $O(\mathcal L\varepsilon^{1.30})$. Expanding the zero price gradient gives the first-order price correction $-L_p^{-1}d_p$. Consequently the first-order change in site derivative paired with $W$ is
\[
 d_X W-(C_p W)\cdot L_p^{-1}d_p .
\]
Indeed the mixed derivatives agree by integrating the continuous second derivatives on small coordinate rectangles in the two orders. Since the reference site-induced price derivative is $-L_p^{-1}C_p W$, this is the right side of (23). The site gradient in ordinary coordinates consists of $m A_i$, giving (23) by (22). The coefficient is Lipschitz in the three configurations by the strip bound on changed cells, Lipschitz price derivatives at the central sites and Lipschitz neighboring potentials. When all present configurations are regular (even with different phases and scales), its alternating projection vanishes by eighth-turn symmetry.

\subsection{A nonzero incoming signal}\label{sec:harmonic}
On the positive-$R$ outgoing orbit fix a sufficiently small section $a_u=\delta_*>0$ in the saddle chart, with first outgoing crossing at time zero. Write $X_*(s)$ for this orbit, with
$\widehat X_*(s)=Q_{bs}X_*(s)$ tending to the standard $Y$ at $-\infty$. At $+\infty$ it tends in these rotating coordinates to a possibly different regular octagon. The rates of shape decay at the ends are $O(\exp(-\lambda|s|))$ by Section~\ref{sec:return}. At the regular configuration a quarter-turn symmetric velocity has an alternating part $(u,v)$ as in Section~\ref{sec:saddle}, and the rest is common rotation and scaling. Recall that $W_\pm=(1,\mp\lambda/b)$ in these coordinates. The differential of $a_u$ is $(u-bv/\lambda)/2$. Hence on a velocity $-JD$ this differential is $(b/(2\lambda))\langle W_-,D\rangle$.

Suppose the immediate finer layer follows $X_*(s)$, in its own time about its exit. Let $\phi$ be its incoming phase minus the central regular phase. Both phases are extrapolated by uniform rotation to the fine exit time, so the first is the phase of the incoming regular octagon even when the actual configuration is distorted. At the regular central configuration and with a regular coarser neighbor if present, the order-$\varepsilon$ coefficient of the $a_u$ equation is
\[
 \Psi(s,\phi)=-\frac{b q^2}{2\lambda M}
 \int_D \dot P_Y[W_-](\sqrt q\,u)\,
  P_{\widehat X_*(s)}(Q_{-\phi+b(1-1/B)s}u)\,du .                 \tag{24}
\]
In fact the two regular terms of the brackets have zero projection and the mean term integrates to zero by alternation. Changing variables in the remaining bracket gives the second factor $q$. The fine and central uniform rotations over this time are $-bs$ and $-bs/B$, respectively. This proves the sign of the argument in (24). The velocity effect after projection changes sign under $\phi\mapsto\phi+\pi/4$.

For some sufficiently small fixed $q$ and $100<B<200$, $qB^3<1$, the continuous function
\[
                 I(\phi)=B^{-1}\int_{\mathbb R}
                          e^{-\lambda s/B}\Psi(s,\phi)\,ds           \tag{25}
\]
is nonzero somewhere. We verify this without requiring a lower bound of computable size. The integrand apart from the weight decays exponentially at both ends by Lipschitz dependence and eighth-turn cancellation. Use the fourth angular coefficient with convention
$(2\pi)^{-1}\int_0^{2\pi} f(r,\vartheta)e^{-4i\vartheta}\,d\vartheta$.
Recall $m_0=I_1/I_0$ from Section~\ref{sec:saddle}. For alternating displacement $(u,v)$ the variation has coefficient
\[
        A_{u,v}(r)=\frac{C_h}{2h}
          \left[u(8r/15-m_0/2)-i v\,2r/15\right].
\]
Indeed on $[-h,h]$ integrate $r(u\cos\vartheta+v\sin\vartheta)-C_h m_0 u$ against the exponential and divide by $2h$ by alternation. The cosine and sine products use $\sin(3h)=\sin(5h)=C_h$. Let $A_*(s,r)$ denote the fourth coefficient of $P_{\widehat X_*(s)}$, and put
\[
        F_4(s)=\int_0^1\overline{A_{1,\lambda/b}(\sqrt q\,r)}\,
                                      A_*(s,r)r\,dr .
\]
It is continuous with decay $O(e^{-\lambda|s|})$. At $-\infty$, $e^{-\lambda s} F_4(s)$ tends to a nonzero real multiple of the same integral with $A_*$ replaced by $A_{1,-\lambda/b}$. In fact the growing coordinate has the nonzero amplitude proved in Section~\ref{sec:return}, the stable coordinate is quadratic there, and the uniform phase tends to its limit with $O(e^{\lambda s})$ error. A rotation of a regular configuration has zero fourth coefficient, so one may remove the common phase before differentiating and then restore the tending-to-one phase factor. Derivatives hold off the rays and bounded difference quotients follow from the Lipschitz prices, justifying the integral limit. As $q\downarrow0$ the coarse factor tends uniformly to a nonzero real constant, and the integral of $A_{1,-\lambda/b}(r)r$ has strictly positive limiting imaginary part. Thus fix $q$ sufficiently small for this nonvanishing, for Section~\ref{sec:shape}, and for $q\,200^3<1$.

Taking the coefficient of $e^{-4i\phi}$ in (25) by integration first in $\phi$ now gives a nonzero constant multiple (for each $B$) of
\[
             \int_{\mathbb R}e^{z s}F_4(s)\,ds,\qquad
                  z=-\lambda/B+4ib(1-1/B).
\]
This transform cannot vanish for the entire indicated interval of $B$. Indeed at every point of $|\Re z|<\lambda$ it has a convergent power series by expanding the exponential and using domination by a smaller exponential decay on compact subdisks. A nonzero first Taylor coefficient at any order would isolate a zero. Accumulating zeros thus imply vanishing on a disk, and by overlapping disks on the connected strip. In particular the transform would vanish for all purely imaginary $z$. To see injectivity directly, multiply those zero integrals at $z=i\xi$ by $\exp(-t\xi^2-i x\xi)$ and integrate in $\xi$, for $t>0$. The absolutely integrable product permits interchange. The inner transform of $\exp(-t\xi^2)$ at $s-x$ is a positive constant depending on $t$ times $\exp(-(s-x)^2/(4t))$, by differentiating in the argument and integrating by parts in $\xi$. After division by its total mass these Gaussians recover $F_4(x)$ as $t\downarrow0$ by rescaling and dominated convergence. This contradicts the nonzero limit coefficient. We can therefore fix $B$ as claimed, and $\phi_0$ with $I(\phi_0)>0$ by the sign change. Choosing $\delta_*$ sufficiently small for the local estimates below presents no restriction, since the argument applies for every sufficiently small section (the local isolated bounds are independent of $B$).

\subsection{Uniform transmission}\label{sec:transfer}
Fix $S_0$ sufficiently large that truncation of (25) at the lower end $-S_0$ leaves a strictly positive value at $\phi_0$. Take the top layer of sites, layer $n$, initially at
\[
             X_n(0)=Q_{\theta_n-bS_0}X_*(-S_0),
             \qquad X_j(0)=Q_{\theta_j}Y\quad (j<n).
\]
Here the $\theta_j$ are freely chosen initial phases modulo $2\pi$. Use $T_j$ for the first outgoing section time in layer units and $t_j=T_j/w_j$ for the physical time when defined. We prove for all sufficiently small $\varepsilon$, uniformly in $n$ and the regularization, the following descending assertion. The top has $T_n=S_0+o(1)$. If all finer crossings have been obtained as below and
\[
         \theta_{j+1}-\theta_j-b(B-1)w_j t_{j+1}
                        =\phi_0\pmod {2\pi},                       \tag{26}
\]
then the next crossing exists and
\[
               T_j=T_{j+1}/B+\lambda^{-1}\log(1/\varepsilon)+O(1).
                                                                    \tag{27}
\]
All crossings are strictly increasing in the section coordinate through a fixed band, and prior to them the shape stays in the saddle chart. The constants in (27) are uniform. In particular we impose the bound
\[
                         T_j\le (1.02/\lambda)\log(1/\varepsilon)   \tag{28}
\]
as part of the induction. We can use (22),(23) up to twice the right side, or any fixed multiple needed.

The scale of every layer differs from one by at most $\mathcal L\varepsilon$ by (22), the $O(\varepsilon)$ closeness from Section~\ref{sec:first} and the two invariants. In a small saddle box its shape and orientation obey
\begin{align*}
 a'&=\operatorname{diag}(\lambda,-\lambda)a
       +O(|a|^2+\mathcal L\varepsilon |a|)
       +\varepsilon L_j+O(\varepsilon^{1.035}),\\
 \omega'&=-b+O(|a|+\mathcal L\varepsilon).
\end{align*}
The coefficient $L_j$ is the projection of (23) in the shape chart. It is bounded and Lipschitz in the local and adjacent configurations and its unstable component is (24) in the indicated special case. The scale divides the isolated shape speed by that scale, since positive common dilation preserves the cells. This explains the error proportional to $|a|$. The shape remainder constant for the isolated equations is fixed before $\delta_*$ is chosen.

We detail two uniform properties used at the induction step. For previously successful crossings,
\[
 \begin{split}
 |a(\tau)| &\le C\big(e^{\lambda(\tau-T_j)/2}+\varepsilon\big),
                  \quad 0\le\tau\le T_j,\\
 Q_{-\theta_j+bT_j} X_j(T_j+s)&\longrightarrow X_*(s)
                       \quad\text{on fixed bounded translated intervals}.
 \end{split}                                                       \tag{29}
\]
The second statement means uniform convergence along any sequence $\varepsilon\to0$ of such layers, using the available times for the top layer. For $n$ the assertions and the crossing follow from fixed-time continuous dependence and the strictly outgoing branch. At the lower endpoint of the translated top interval the initial time is $-T_n\to-S_0$.

For clarity, these properties follow independently of the induction depth from successful crossings obeying (28), remaining in the small box before exit, and, for non-top layers, having $T_j\to\infty$. Indeed integrate the unstable equation backward from $\delta_*$ at $T_j$ and the stable equation forward from zero. With $\mathcal W(\tau)=e^{\lambda(\tau-T_j)/2}+\varepsilon$, both convolution kernels $e^{-\lambda|\tau-\sigma|}$ on their respective half intervals send $\mathcal W$ to at most $C_\lambda\mathcal W$. The nonlinear term is at most $(C r_*+\mathcal L\varepsilon)|a|$ in a box of small radius $r_*$. Taking the sup norm divided by $\mathcal W$ and absorbing proves the first assertion, taking $r_*$ small and $\delta_*$ well inside it. For the second, translate at an arbitrary sequence of non-top crossings. By equicontinuity take limits on compact time intervals. The limit solves the isolated equation by the integrated velocity bound, has unit scale and energy $b$, and approaches the saddle backward in shape by the first assertion. At time zero $a_u=\delta_*$, so it lies on the unique local outgoing branch. In detail within the box the incoming branch has $|a_u|\le C|a_s|^2$ and leaves that box backward in finite time from any nonsaddle point, by the sign of its stable derivative. It is excluded by remaining inside for all negative times. The other branch and its time parametrization are fixed by the section. For every fixed large $M'$ the drift of $\omega$ from $\theta_j-b\tau$ up to $T_j-M'$ is at most $C e^{-\lambda M'/2}+\mathcal L\varepsilon$, by the first assertion. Taking limits then $M'\to\infty$ fixes the incoming orientation as in $X_*$. This proves the stated uniformity by subsequence contradiction.

Now put $\tau_0=T_{j+1}/B$. On $[0,\tau_0+H]$ for each fixed $H>0$ the slow shape in layer $j$ and all coarser shapes in their corresponding time ranges are $O_H(\varepsilon^{.98})$. Indeed they start at zero and comparison in a small box at rate $1.1\lambda$ gives $C\varepsilon\exp(1.1\lambda(\tau_0+H))$ as an upper bound, closing the small-box assumption by (28) and $B>100$. Their phases thus differ from uniform rotation by $o(1)$. In the slow unstable equation use the integrating factor $\exp(-\lambda(\tau-\tau_0))/\varepsilon$. The weight before division by $\varepsilon$ is at most $\varepsilon^{-1.02/B}$. The integrated errors from the quadratic, scale and $\varepsilon^{1.035}$ remainders tend to zero, since even the smallest remaining exponent $.035-1.02/B$ is positive.

On fixed intervals about $\tau_0$ the remaining unstable coefficient tends to $\Psi(B(\tau-\tau_0),\phi_0)$ by (26),(29). Indeed the finer phase at its exit after uniform rotation is $\theta_{j+1}-bT_{j+1}$ and the slow phase is $\theta_j-bT_{j+1}/B$. The coarser neighbor has vanishing shape regardless of phase. For $\tau\le\tau_0$ the absolute coefficient is bounded by
\[
        C\exp(\lambda B(\tau-\tau_0)/2)+C_H\varepsilon^{.98}
\]
by (29) and cancellation at regular shapes for all phases and nearby scales. The weighted exponential gives an integrable tail since $B>100$, and the second term after weighting tends to zero in integral. Consequently
\[
 \frac{e^{-\lambda H}}{\varepsilon}a_u(\tau_0+H)
   =\frac1B\int_{\mathrm{start}}^{BH} e^{-\lambda s/B}\Psi(s,\phi_0)\,ds+o(1),
                                                                    \tag{30}
\]
where the lower endpoint is $-S_0$ when $j+1=n$ and $-\infty$ otherwise. Forward damping gives $|a_s(\tau_0+H)|\le C\varepsilon$ from the bounded forcing and the preceding small-shape bound, with $C$ independent of the chosen fixed $H$ for sufficiently small $\varepsilon$. Choose $H$ large enough that both integrals including the factor $1/B$ have a common strictly positive lower bound, and $a_u(\tau_0+H)/\varepsilon$ exceeds any fixed prescribed multiple of the bounded forcing and stable bound.

Thereafter $|a_s|\le a_u$ and $a_u'\ge\lambda a_u/2$ until $a_u=\delta_*$. Indeed at either cone boundary the linear terms point strictly inward at speed $2\lambda a_u$ in the difference, whereas the errors are bounded by $C a_u^2+\mathcal L\varepsilon a_u+C\varepsilon$. Reduce the section size in the initial choice for the quadratic term and use the chosen lower bound for $a_u/\varepsilon$ for the last term. The inequalities hold with room near the boundary so integration excludes exit also for almost everywhere velocities. In this cone
\[
             |(\log a_u)'-\lambda|\le C(a_u+\mathcal L\varepsilon+
                                                        \varepsilon/a_u).
\]
The integral of the right side is bounded up to the section or the horizon by exponential growth and the lower bound in (30). Thus the section must be reached before (28), since $1+1.02/B<1.02$, and (30) gives (27) with a fixed additive bound. The cone estimates continue a fixed distance past the section inside the small box, giving a uniform positive velocity through a fixed band. Before $\tau_0+H$ the shape is too small for an earlier crossing.

To make the uniform induction explicit, require earlier non-top successes to obey also $T_j\ge (1/(2\lambda))\log(1/\varepsilon)$ and to stay in the chosen small box up to crossing. These conditions suffice for (29) together with (28) and the crossing definition. If the implication for the next layer failed at arbitrarily small $\varepsilon$, take a sequence of first failures. The finer layers already treated satisfy (29) along this sequence by the argument independent of depth. The uniform estimates (30) and the cone argument then give all required conditions including (27) and the lower bound, a contradiction. Thus one sufficiently small $\varepsilon$ works simultaneously for every $n$.

\section{Phase selection and distinct limiting solutions}\label{sec:limit}
\subsection{Simultaneous phases}\label{sec:phases}
Fix a sufficiently small $\varepsilon$ and an arbitrary $n$ and admissible mesh. We solve (26) simultaneously despite the dependence of every crossing time on all initial angles. Fix $\theta_n$ and use differences $u_j=\theta_{j+1}-\theta_j$ for $1\le j<n$ as coordinates on the torus $\mathcal T=(\mathbb R/2\pi\mathbb Z)^{n-1}$. Take $S_n=\mathcal T$. On this set $t_n$ is continuous. Indeed the trajectories are continuous in the initial phases for these fixed parameters, and the first crossing is strictly increasing in a band with the shape in the chart through this crossing. For any one parameter, every compact initial segment ending strictly before the crossing has a strict margin to the section. Nearby parameters preserve the margin and also bracket the crossing by values just before and just after it. The same reasoning applies to every subsequent first crossing relative to the set on which it has been constructed.

Descending, extend $t_{j+1}$ from the closed set $S_{j+1}$ to a bounded continuous real function $\widetilde t_{j+1}$ on $\mathcal T$ and put
\[
 S_j=\{u\in S_{j+1}:u_j=\phi_0+b(B-1)w_j\widetilde t_{j+1}(u)
                                                     \pmod {2\pi}\}.
\]
Then $S_j$ is closed and $t_j$ exists and is continuous on it by Section~\ref{sec:transfer}. The extension used here follows directly from uniform continuity. For a continuous $f$ on a nonempty compact subset with $|f|\le M_0$, use $\inf_y(f(y)+L\,\mathrm{dist}(x,y))$ over the subset and clamp to $[-M_0,M_0]$. This is Lipschitz and approximates $f$ there uniformly as $L\to\infty$, by separating points within a small distance from the others. Reduce the error by half at each stage, extending the residuals and summing the uniformly convergent series. Zero functions and empty subsets allow the zero extension.

The continuous bounded map on $\mathbb R^{n-1}$ with coordinates
\[
              u\longmapsto\phi_0+b(B-1)w_j
                          \widetilde t_{j+1}(u\bmod 2\pi)
\]
has a fixed point. Reducing the point modulo $2\pi$ and descending from $S_n$ shows it is in $S_1$. All the true phase constraints are satisfied.

To verify the fixed point assertion, observe first that the image lies in a large closed simplex, for example $u_i\ge-R$ and $\sum u_i\le(n-1)R$ for large $R$. In barycentric coordinates of a $d$-simplex a continuous self-map $f$ has a fixed point. Otherwise label each vertex $v$ in successive barycentric subdivisions by some coordinate $i$ with $v_i>f_i(v)$. A vertex on a face can use only that face's original indices. For completeness, a subdivision consists of the simplices spanned by barycenters of nested nonempty faces. Ordering the coordinates of a point in decreasing order expresses it as the convex combination of the centers of the successive largest coordinate sets with weights $k(v_{(k)}-v_{(k+1)})$, appending a final zero. Thus these simplices cover, meet face to face and restrict to the same subdivision on shared faces. Diameters shrink by a factor at most $d/(d+1)$ since the barycenter of the larger nested face contains at least $1/(d+1)$ of the smaller center in its average. In any such triangulation the number of fully labeled simplices is odd by induction from dimension zero. Count incidences of top simplices with facets carrying labels $0,\ldots,d-1$. Interior facets count twice, one simplex on each side by face-to-face covering. Boundary facets with those labels lie on the face opposite $d$ and count an odd number by induction. A top simplex contributes one for all labels, two for just $0,\ldots,d-1$ and zero otherwise. Hence there are fully labeled shrinking simplices. A subsequential limit of their vertices satisfies $v_i\ge f_i(v)$ for all coordinates and thus equality by the sums, a contradiction. This proves the fixed point assertion.

\subsection{The limit}\label{sec:solution}
For each $n$ choose an admissible $\kappa_n\to0$ and the phases just found. Write $\nu_n(t)$ for the resulting dual law before undoing the rotating frame. The compact support bound initially is uniform in $n$ for fixed $\varepsilon$, and speed is bounded by one for all times. The uniform density bound is preserved by the flow. At all rational nonnegative times take simultaneous subsequential narrow limits by Section~\ref{sec:analysis}. For every continuous function on the common compact box for a finite time interval its modulus of continuity bounds the change of the integral at times separated by the same distance. Thus on every such interval those integrals converge uniformly by approximation with finite rational time nets. At every time compactness supplies a probability realizing the limiting integrals, unique by the continuous tests and with the same density bound. This defines a narrowly continuous curve $\nu(t)$. The densities can be used measurably in space-time. For example on each bounded time interval take the step functions of dyadic spatial masses divided by volumes as in Section~\ref{sec:analysis}. Box masses are measurable by continuous approximation and zero boundary mass. Integrating the squared-norm identity in time gives a measurable subsequential limit almost everywhere with the prescribed law for almost every time. On the exceptional null times use the individual densities already obtained, working with completed space-time measure.

At any fixed $t$ the convolved law of the last mesh point has the same narrow limit by the $\kappa_n+\kappa_n^2$ displacement bound. Its optimal joint law converges to the unique optimal law $\pi_t$ for $\nu(t)$ by Section~\ref{sec:potential}. Replacing the convolved coordinate by the current particle changes continuous tests by $o(1)$ by the same bound. The laws $\pi_t$ are narrowly continuous by that stability statement. For any smooth compactly supported time-space test $\varphi$ on the closed forward half-line, integrate the chain rule along the approximating trajectories. The actual velocity differs from the conditional average of $-Jx$ by $O(\kappa_n)$ in unscaled units. All terms on a fixed test interval are uniformly bounded. Dominated convergence therefore gives
\[
   \int_0^\infty\!\int
      (\partial_t\varphi(t,y)-Jx\cdot\nabla_y\varphi(t,y))\,d\pi_t(x,y)\,dt
                 +\int\varphi(0,y)\,d\nu(0)(y)=0 .
\]
For every $t$, $x$ is the convex gradient at $y$ almost surely by absolute continuity. The potentials normalized on the ball and their restricted conjugates vary continuously on compact sets in time, hence coordinate difference quotients give jointly measurable representatives. Thus this is exactly the rotating equation including the initial condition.

The initial law $\nu(0)$ is invariant under $Q_{\pi/4}$, since all initial populations together apart from layer $n$ have this symmetry and $m_n\to0$. On the other hand by (27),(28) and the lower time bound the exit times $t_1=T_1$ lie in a compact subinterval of $(0,\infty)$ independent of $n$. Pass to a further subsequence with limit $t_*$. Recall $d_1=r_1/w_1=\sqrt{2h_1}$ and let $m_1$ be as before, the mass between depths $h_2$ and $h_1$. Both are fixed as $n$ varies. Use a continuous test supported in height near $z_1$, equal on the whole first layer at exit to
\[
                         ((y_1+i y_2)/d_1)^4
\]
and zero on all other layers, base and top. Use a height cutoff equal to one on the first vertical interval and supported in the gap from all others, and a radial cutoff equal to one for $|y_h|/d_1\le 3$ and zero beyond $4$. Such a test works for every $n$ by height preservation, (14) and the compact family. It changes sign under $Q_{\pi/4}$. By (22) its integral divided by the fixed positive $m_1$ differs by $O(\varepsilon^{1.04})$ from
\[
                   \tfrac12(a_1^4 e^{4i\alpha}+a_2^4 e^{4i\beta})
\]
where the two representative radii here include their actual scale. This uses the bounded Lipschitz constant of the fourth power on the indicated disk. The expression can vanish only for equal radii and phase difference $2h$ modulo $4h$, hence at the saddle shape. On the compact local section $a_u=\delta_*$ within the small closed box and with scale between $1/2$ and $2$ its absolute value has a strictly positive minimum independent of $\varepsilon,n$. In the initial choice of $\varepsilon$ take the error below half that minimum. By uniform narrow convergence in time the limiting test integral at $t_*$ is nonzero. A real or imaginary part detects a difference.

Consequently $\nu$ and $(Q_{\pi/4})_\#\nu$ are distinct solutions with the same initial law, since simultaneous rotation preserves the optimal law relation and commutes with $J$. Both have the uniform bounds on every finite interval. Applying the common transformation of Section~\ref{sec:base} preserves the difference at $t_*$ and the common initial datum, and gives the required two distributional solutions for the volume-one ball.

\paragraph{AI disclosure.}
OpenAI Codex developed the argument, performed exploratory numerical tests, drafted the manuscript and checked the mathematical reasoning.
\end{document}